\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Plane cubics and polynomial dependence on the input},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Plane cubics and polynomial dependence on the input}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Over one effective finitely generated subring of \(\Q(S)\), deciding
whether a plane cubic has a point is computably enumerable complete.
On this same ring the least degree that represents all computably
enumerable sets by equations with polynomial input and two unknowns
is four.
We prove the lower bound by finding a decidable subprogression for
each finite list of plane cubic families by local transfer, and
we construct a set for which even agreement up to density zero fails.
For the upper bound we impose a relation between the second and
third coefficients of an expansion at a closed point.
This also gives a quartic surface and a four-variable family that is
cubic in three variables.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

The general representation theorem of Davis, Putnam, Robinson and
Matiyasevich~\cite{DPR,Mat} does not impose a small degree and a
small number of unknowns at the same time. Grunewald and
Segal~\cite{GS68} decide quadratic equations over the integers.
For integral points on curves we use Baker and Coates~\cite{BC79}
in genus one and Poulakis and Voskos~\cite{PV79,PVtwo79} in genus
zero. In particular these results decide plane cubics over \(\Z\).
We change the ring of witnesses, keeping the coefficients integral.
Our starting points are the descent of quadratic equations and
the decision procedure for nonnormal cubics in~\cite{Full56}.
The new issue is how the input enters a family of equations.

\begin{definition}
A polynomial representation of \(D\subseteq\mathbb N\) over \(A\)
in two unknowns is a polynomial \(P\in\Z[e,x,y]\) for which
\(e\in D\) if and only if \(P(e,x,y)=0\) has a solution in \(A^2\).
Its degree is measured in \(x,y\) together.
For a computable reduction to the decision problem one may instead
compute the entire coefficient list from \(e\).
\end{definition}

\begin{restated}{th:uniform83}
There is an effective finitely generated domain
\[
              \Z\subset A\subset B=\Z[S,1/F]\subset\Q(S)
\]
with fraction field \(\Q(S)\), constant ring \(\Z\) and
normalisation \(B\), with the following properties.
All equations have ordinary integer coefficients.
\begin{enumerate}
\item Every single quadratic equation in any number of
variables has an \(A\)-point exactly when it has a
\(\Z\)-point. The decision problem for a single plane cubic
over \(A\) is computably enumerable complete.
\item For each polynomial \(P(e,x,y)\) of degree at most
three in \(x,y\), every infinite arithmetic progression
of nonnegative inputs contains an infinite subprogression
on which the \(A\)-point problem for \(P\) is decidable.
The same holds for any fixed finite Boolean combination
of such tests. Some computably enumerable set differs from
every such combination on a set of positive upper density.
\item Every computably enumerable set of nonnegative integers
is represented over \(A\) by a polynomial \(P(e,x,y)\)
of degree four in the unknowns. Thus the least degree for
uniform representation of all such sets is four, while
the least undecidable degree is three.
\item With three or four unknowns the same subprogression
assertion holds for cubics whose generic projective closure
is geometrically integral and nonnormal. In three variables
one polynomial of degree four in the unknowns again suffices
for each computably enumerable set, even with these geometric
conditions.
\end{enumerate}
\end{restated}

Figure~\ref{fig:degree83} compares the two coefficient rules.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=3.8em,row sep=1.3em]
 w\arrow[r,mapsto]&25\cdot4^w\arrow[r,mapsto]&
 \text{plane cubic}\\
 w\arrow[r,mapsto]&5714w\arrow[r,mapsto]&
 \text{plane quartic}
\end{tikzcd}
\caption{Two ways to use the same integer code \(w\). The ring
and the list of quadratic relations are fixed in both rows.}
\label{fig:degree83}
\end{figure}

For instance the code \(w=2\) gives \(25\cdot4^2=400\)
in the cubic and \(5714\cdot2=11428\) in the quartic.
The first rule can be computed at each integer. Its ratios
at successive integers are four, whereas the ratios for any
nonzero polynomial tend to one. The lower bound below applies
to all plane cubic families with polynomial coefficients.
The last section of the construction uses an auxiliary integer
prime to replace the exponential by a polynomial in a fourth
unknown. None of these changes of coefficients gives a
reduction to the three- or four-variable problem over \(\Z\).
\section[Uniform equations and the cubic threshold]{A cubic decision problem and the degree of a uniform representation}
\label{sec:uniform83}

An algorithm allowed to compute the coefficients of a new
equation from its input can use an exponential. A single
polynomial containing the input as an indeterminate cannot
do that by substitution alone. We prove that this distinction
changes the least degree over one fixed ring.

\begin{theorem}\label{th:uniform83}
There is an effective finitely generated domain
\[
              \Z\subset A\subset B=\Z[S,1/F]\subset\Q(S)
\]
with fraction field \(\Q(S)\), constant ring \(\Z\) and
normalisation \(B\), with the following properties.
All equations have ordinary integer coefficients.
\begin{enumerate}
\item Every single quadratic equation in any number of
variables has an \(A\)-point exactly when it has a
\(\Z\)-point. The decision problem for a single plane cubic
over \(A\) is computably enumerable complete.
\item For each polynomial \(P(e,x,y)\) of degree at most
three in \(x,y\), every infinite arithmetic progression
of nonnegative inputs contains an infinite subprogression
on which the \(A\)-point problem for \(P\) is decidable.
The same holds for any fixed finite Boolean combination
of such tests. Some computably enumerable set differs from
every such combination on a set of positive upper density.
\item Every computably enumerable set of nonnegative integers
is represented over \(A\) by a polynomial \(P(e,x,y)\)
of degree four in the unknowns. Thus the least degree for
uniform representation of all such sets is four, while
the least undecidable degree is three.
\item With three or four unknowns the same subprogression
assertion holds for cubics whose generic projective closure
is geometrically integral and nonnormal. In three variables
one polynomial of degree four in the unknowns again suffices
for each computably enumerable set, even with these geometric
conditions.
\end{enumerate}
\end{theorem}

Proposition~\ref{prop:local83} gives an effective modulus through
each specified insoluble input outside a decidable set of
density zero. The subprogression assertion is a restriction on families.
It does not give a uniform procedure to find the subprogression.
With one more variable we will also exhibit a family that is
cubic in the first three variables, uses its fourth variable
only in one fixed polynomial coefficient, and represents every
computably enumerable set with polynomial input.

\begin{example}
Take the two integers \(u=100,\ G=484\) and put \(t:=G-u=384\).
On our plane cubic the values \(X=t^2/G,\ Y=t^3/G\)
satisfy \(Y^2=X^2Y+uX^3\), since \(t^2=X(t+u)\).
Modulo \(2857\) these coordinates are \(588,89\).
We will keep these residues while changing the constant
term of a local expansion to \(100\). In particular the
constant tuple just computed does not give an integral solution.
\end{example}

\subsection{A restriction on cubic families}

We first give the argument that rules out uniform representation.
We use the following properties, verified below. The distinct
primitive irreducible factors \(f_i\) inverted in \(B\) have
degrees powers of seven. There is an irreducible \(J\) of
degree a power of seven, coprime to \(F:=\prod_i f_i\).
Modulo \(J\) each \(f_i\) has a rational nonzero value \(a_i\).
The classes
\[
        (f_i/a_i-1)/J\bmod J
\]
are linearly independent over \(\Q\). Write
\(A^0=\Q A\), \(B^0=\Q B\). Every element of \(A^0\)
is a rational constant modulo \(J^2\), and
\(A=B\cap A^0\). The ring \(B\) admits integral evaluations
in a nonempty open set of \(\Z_p\) for each prime \(p\).
In particular a finite list of nonzero rational functions
can be kept nonzero in those evaluations.

A unit of \(B^0\) is \(C\prod_i f_i^{n_i}\) with
\(C\in\Q^\times\) and \(n_i\in\Z\). Its logarithmic linear
term at \(J\), meaning the coefficient of \(J\) after
division by its residue, is zero only for a constant.
Moreover, there is no nonconstant \(U\) for which both
\(U\) and \(1-U\) are units of \(B^0\).
Their logarithmic linear terms would be proportional over
\(\Q\), since each residue is rational and nonzero.
Independence gives proportional exponent vectors. This
would make a nontrivial product of powers of \(U,1-U\)
constant, impossible in the rational function field
\(\Q(U)\) by taking orders at zero and one.

\begin{lemma}\label{lem:chart83}
Let an affine cubic over \(\Q\) have geometrically integral
nonnormal projective closure. If there is an \(A\)-point
and no ordinary integral point, an invertible rational affine
change of coordinates puts the point in one of two forms,
up to free coordinates:
\[
 \big(U+U^{-1}-2,(U-1)^3/U\big),\qquad
 \big(U+U^{-1}-2,V,UV\big),\qquad
 U=\prod_i(f_i/a_i)^{n_i}\ne1 .
\]
In both cases the transformed coordinates belong to \(A^0\).
\end{lemma}

\begin{proof}
The unique double space and the projections from it
are those proved in Theorem~448.4 of~\cite{Full56}.
If the space lies at infinity we have a univariate
coefficient row with the other variables linear.
Take the integral unimodular coordinates there. For constant
polynomial gcd, the finite congruence test succeeds by
integral evaluations. For nonconstant gcd \(g\), the value
\(g(t)\) divides a nonzero constant in \(B^0\) by the
B\'ezout identity with the constant part of the equation.
Thus \(g(t)\) is a unit of \(B^0\) in \(A^0\), hence constant.
So \(t\) is constant, hence integral, and the linear equation
again has a solution by its local tests.

For an affine centre use transverse coordinates \(X,Y\)
and write
\[
      A_2(X,Y)+B_3(X,Y)+\sum z_j C_j(X,Y)=0
\]
with the degrees and lattice of~\cite[(1294)]{Full56}.
A point on the centre, or one whose direction is constant,
gives an integral solution. Indeed in the latter case take
a primitive rational direction, represented by an integral
pair of gcd one. The scale belongs to \(B\) by B\'ezout,
and after division by its square the equation is linear
with a congruence on the scale. Every local test passes by
evaluation. The same argument for the centre uses just
the lattice congruence.

Put \(G:=\gcd(B_3,C_j)\) and suppose the direction is
nonconstant. A constant \(G\) or a power of one linear
form already gives descent by Theorem~448.5 of~\cite{Full56}.
For any geometric root of \(G\), every preimage on the
projective \(S\)-line under the direction map must lie
over \(F=0\) or infinity. In fact at another point take
out the minimum order of \(X,Y\) and reduce the resulting
equation there. The scale and \(z_j\) are regular, so
the direction would annihilate both \(G\) and \(A_2\).
This contradicts coprimality. The direction map is
surjective over the algebraic closure. The field of each
root of \(G\) therefore embeds in a field of degree a power
of seven, and its degree is at most three. All roots are
rational. Three distinct ones are impossible: sending them
to \(0,1,\infty\) would give a nonconstant unit with unit
complement.

For two roots take them to the coordinate axes and write
\(R=X/Y\), a unit of \(B^0\). If \(G\) is cubic the
\(C_j\) are zero and we may arrange \(B_3=bXY^2\).
Then \(Y=-A_2(R,1)/(bR)\), \(X=RY\).
Since \(X,Y\in A^0\) and the first coefficient of \(R\)
is nonzero, \(Y\) vanishes at \(J\) and has zero first
coefficient. Hence \(A_2(R,1)\) as a polynomial in \(R\)
has a double root at the rational residue \(r=R\bmod J\).
Set \(U:=R/r\). Now \(Y\) is a nonzero constant multiple
of \((U-1)^2/U\) and \(X=r UY\), giving the first form.

If \(G\) is quadratic, some \(C_j\ne0\). Absorb the
linear form \(B_3/G\) into the linear coordinates. We
obtain \(Z=\alpha R+\beta+\gamma/R\) with
\(\alpha\gamma\ne0\), by coprimality. Its first coefficient
forces \(r^2=\gamma/\alpha\). After scaling and translation
of \(Z\), and taking \(V=Y,\ U=R/r\), we obtain the second
form. Either sign of the square root can be used as a
separate chart. In each case \(U\) has residue one.
Both parametrisations satisfy the original polynomial
identically, also when the transverse coordinates vanish.
\end{proof}

\begin{lemma}\label{lem:progression83}
Consider a polynomial family of geometrically integral
cubics with generically nonnormal projective closure over
\(\Q(e)\), allowing any number of variables. On a
subprogression of any prescribed infinite progression
the existence of an \(A\)-point is decidable.
\end{lemma}

\begin{proof}
All the linear choices in the preceding argument can be
made over \(\Q(e)\) away from finitely many parameter
values once the necessary rational roots exist over this
field. Indeed the unique double space descends by uniqueness.
It gives the same rank calculations by rational linear
algebra, and the degree and multiplicity conditions on
the binary gcd persist off a finite set by polynomial
division and resultants. The transformation for each
fibre used to prove descent may be integral unimodular,
while for writing a rational chart any rational basis
suffices. For precision, changing an affine splitting of
the transverse projection adds a linear combination of
the \(C_j\) to \(A_2\) and a combination with linear
coefficients to \(B_3\). This preserves the common
directions and the restrictions of \(A_2\) there, up to
the change of transverse basis.

With two distinct roots the only possible splitting
test for the directions is a quadratic square class,
since a repeated root of a binary cubic is rational.
The additional critical value in the second chart also
requires just a square class. If a required rational
function is nonsquare in \(\Q(e)\), there is a
subprogression where it is never square. For a constant
times a square this follows on avoiding zeros and poles
if the constant is nonsquare. Otherwise choose an
irreducible factor of odd order and a large prime with
a simple root of that factor away from all other factors
and the progression modulus. Such primes exist by
Chebotarev~\cite[Chapter 8]{Cheb51}. Lift the root modulo
the prime squared to give order exactly one in the factor.
This subprogression excludes the chart. Thus after
restriction and removal of finitely many exceptional
parameters, all needed charts use rational functions of
the parameter, or descent already applies.

If every parameter in the remaining progression is
affirmative we are done. Otherwise fix an input
\(e_0\) there with no \(A\)-point. We prove that on some
subprogression through \(e_0\) every affirmative input
has an ordinary integral solution.

Let \(S_0\) be a finite set of primes including those
of the numerators and denominators of every \(a_i\),
and the denominators of both changes of coordinates in
each chart evaluated at \(e_0\). We may include two.
For the Gauss absolute value at \(p\), a rational function
has the quotient of the maximum coefficient absolute values
in its numerator and denominator. A member of \(B^0\)
belongs to \(B\) precisely when these absolute values
are at most one for all \(p\): write it with denominator
a power of the primitive \(F\) and use multiplicativity.

Suppose \(e'\) is sufficiently close to \(e_0\) at \(S_0\)
and admits a point in one of the charts over \(A\).
The original coordinates have Gauss absolute values at
most one. All transformed coordinates are therefore
bounded at these primes independently of the point and
of \(e'\), by continuity of the rational changes. Use
the same transformed coordinates in the inverse affine
change at \(e_0\). Their images still have Gauss absolute
values at most one at \(S_0\), since the coefficient
changes can be made arbitrarily small uniformly against
these bounds. This step does not assert integrality at
the other primes.

Outside \(S_0\) both \(U\) and \(U^{-1}\) have Gauss
absolute value one by their displayed product. To finish,
multiply \(V,UV\) when present and the free coordinates
by a common nonzero rational integer that clears their
denominators outside \(S_0\) and is sufficiently close
to one in \(S_0\). This is possible by the Chinese
remainder theorem. It preserves the chart identities
and the bounds at \(S_0\). The inverse change at \(e_0\)
now gives coordinates in \(B\) which also belong to
\(A^0\) by rational linearity. This gives an \(A\)-point
at \(e_0\), a contradiction. Closeness at the finite set specifies a
subprogression. There the ordinary algorithm of
Theorem~448.4 of~\cite{Full56} decides the question.
\end{proof}

\begin{proof}[Proof of the restrictions in Theorem~\ref{th:uniform83}]
For a plane family one must also handle the other generic
geometries. Degree drops and changes of geometric factorisation
type or smoothness may be confined to a finite exceptional
set by constructibility. For a smooth projective cubic a
nonconstant rational point over \(\Q(S)\) would give a
nonconstant map from the projective line to a genus-one curve,
contrary to Riemann--Hurwitz. For a geometrically reducible
cubic a geometrically irreducible component defined over
\(\Q\) has degree at most two and admits descent by the
quadratic assertion proved below. A point on a component
not defined over \(\Q\) lies on its distinct conjugates,
so is constant by finiteness of the intersections.
Repeated components are counted once. The ordinary integral
question for plane cubics is decidable by
Baker and Coates~\cite{BC79} and Poulakis and
Voskos~\cite{PV79,PVtwo79}, as in Corollary~436.4 of~\cite{Full56}.
For the remaining projective cubics singularity implies
nonnormality, so Lemma~\ref{lem:progression83} applies.
Successive restriction deals with every finite Boolean
combination, also with the indicated nonnormal families.

For an explicit separation, let \(D_0\) be a computably
enumerable set whose restriction to each progression is
undecidable. To construct one, list all infinite arithmetic
progressions in \(\mathbb N\). For each pair \((j,k)\)
in an effective order of type \(\mathbb N\), reserve
the least unused term of progression \(j\) and enumerate
it into \(D_0\) precisely when machine \(k\) halts on
input \(k\). Use dovetailing for these tests. The reserved
term is computable from the pair, giving the claimed
reduction on each progression. This set cannot have any
of the cubic representations just considered.
\end{proof}

\begin{proposition}\label{prop:local83}
For each plane family of degree at most three, and for
each family covered by Lemma~\ref{lem:progression83}, one
can compute a decidable exceptional set \(T_0\) of natural
density zero and a positive integer \(m(a)\) for each
\(a\notin T_0\) such that
\[
 b\equiv a\pmod{m(a)},\quad
 X_b(A)\ne\varnothing,\quad X_b(\Z)=\varnothing
 \quad\Longrightarrow\quad X_a(A)\ne\varnothing .
\]
Here \(X_a\) denotes the equation at input \(a\).
In particular, for each such \(a\) with no \(A\)-point,
the whole residue class through \(a\) has the ordinary
integer decision procedure. There is also a computably
enumerable set which disagrees with every finite Boolean
combination of these families on a set of positive upper
density.
\end{proposition}

\begin{proof}
Keep the finite exceptional parameters of the preceding
proof. These can be found by polynomial factorisation,
elimination and the nonzero minors and denominators used
in the generic calculation. For example, singularity and
the existence of a double linear space are first-order
conditions over the algebraic closure, as is factorisation
with given degrees. Elimination in characteristic zero gives
a finite list of univariate polynomial tests. One discards
only the zeros of nonzero polynomials. The unique generic
double space can be found by enumerating rational bases
over \(\Q(e)\) after its existence is established.

In a case requiring a nonsquare function \(g\in\Q(e)^\times\)
to specialise to a square, add all its square specialisations
to \(T_0\). Stop that branch at its first such test, so it
is never necessary to compute a further test over a
quadratic extension. Also discard the finitely many zeros
and poles. The resulting set is decidable. To see that its
density is zero, use the odd-order factor from the proof of
Lemma~\ref{lem:progression83} unless \(g\) is a nonsquare
constant times a square, in which case there is nothing to
prove. At each sufficiently large prime \(p\) splitting
completely in the splitting field of the factor, choose a
simple root. Exactly \(p-1\) of its \(p\) lifts modulo
\(p^2\) force order one in that factor and hence odd order for \(g\). Their exclusion at all
primes of a finite list gives the upper density bound
\[
             \prod_p \big(1-(p-1)/p^2\big).
\]
The reciprocals of the splitting primes have divergent
sum by Chebotarev, so this bound tends to zero. At any
remaining \(a\) a nonsquare \(g(a)\) stays nonsquare
on an effective residue class through \(a\). For example
search for an odd prime where it is a nonsquare unit,
which exists by the same theorem, and use continuity.
This removes the branch throughout that class.

For the surviving rational charts the earlier transfer
works from \(b\) to \(a\) without first deciding the
question at \(a\). Here are details of effectiveness.
Use affine matrices in homogeneous coordinates, adjoining a
last coordinate one. At each prime in \(S_0\) for \(a\)
choose \(p^L\ge1\) bounding the matrix norm of the forward
change at \(a\), with the maximum norm on entries. Require
the forward matrix at \(b\) to differ by at most one and
the inverse matrices at \(a,b\) by at most \(p^{-L}\).
A sufficient congruence follows by clearing the denominators
and expanding in \(b-a\) until each denominator has the same
order as at \(a\) and the indicated bounds hold. The
ultrametric inequality then gives integrality at this prime
before the final common scaling, exactly as above. Combining
the congruences and increasing the modulus beyond the
distances to the finite exceptions proves the implication.
If the generic geometry already gives descent there are only
the finite exceptions to avoid. A given finite list can use
the union of the exceptional sets and a common multiple
of the moduli.

Finally enumerate all infinite progressions and all programs
with binary output. Schedule every pair infinitely often.
At stage \(j\ge1\) reserve the terms of the scheduled
progression in \([2^{j^2},2^{(j+1)^2})\). If its program
halts on all these terms, enumerate exactly those with
output zero. Run the finite batches by dovetailing.
For any given Boolean combination the previous proofs
give a progression and a program deciding it there.
On each block assigned to this pair the new set disagrees
with the combination at every reserved term. Since the
ratio of consecutive endpoints tends to infinity, the
relative upper density of disagreement on this progression
is one. Its ordinary upper density is at least the reciprocal
of the progression step.
\end{proof}

For example, for \(g(e):=e\) and \(p=3\) the root zero has
lifts \(0,3,6\) modulo nine. The last two have valuation one,
so this prime alone gives the upper bound \(7/9\).

\subsection{A divisor condition with a polynomial parameter}

Here is an elementary way to supply a fourth coordinate.
The coefficient in Corollary~444.8 of~\cite{Full56} was restricted
to an antichain under divisibility. We use a polynomial
in the input and one additional argument. The argument
will be specialised in a localisation of the integers, so
ordinary prime divisibility alone would not suffice.

\begin{lemma}\label{lem:code83}
Put
\[
 \begin{gathered}
 d_*:=1489,\quad q:=2857,\quad S_*:=\{2,3,5,q\},\quad
 C_k:=1028520 k+399980,\\
 P(k,l):=l\big(d_*(l^2+C_k)^2-1\big).
 \end{gathered}
\]
Let \(k,e\in\mathbb N\) and let \(r\equiv7\bmod d_*\)
be any prime exceeding \(100(C_k+1)^2\).
For \(l\in 7+d_*\Z[S_*^{-1}]\) we have
\[
 P(e,l)\mid P(k,r)\ \text{in }\Z[S_*^{-1}]
                   \quad\Longleftrightarrow\quad e=k,\ l=r .
\]
\end{lemma}
\begin{proof}
Write \(l=a/b\) in lowest terms with \(b>0\).
The number \(d_*\) is prime. The elements \(-1,2,3,5,q\)
are squares modulo \(d_*\), whereas \(7\) is a nonsquare,
as raising to \(744\) verifies. Thus \(a\) is a nonsquare
modulo \(d_*\). Every prime divisor of
\(B_k:=d_*(r^2+C_k)^2-1\) is a square modulo \(d_*\):
for odd primes use quadratic reciprocity and for two
use the preceding calculation. Necessarily \(r\mid a\).

Put \(B':=d_*(a^2+C_e b^2)^2-b^4\), positive and at least
\(d_* a^4\). Neither \(5\) nor \(q\) divides \(B'\).
Indeed \(C_e\) vanishes modulo both, \(d_*\equiv4\bmod5\)
and \(d_*^{714}\equiv-1\bmod q\), precluding a fourth
power of \(b/a\) when \(a,b\) are units. The cases of a
nonunit follow by coprimality. At two the order is zero
unless both \(a,b\) are odd. Then \(C_e\equiv4\bmod8\)
and \(d_*\equiv1\bmod16\) give order three.
At three a factor occurs only for \(3\mid a\), and
then has order one since \(C_e\equiv2\bmod9\) and
\(d_*\equiv4\bmod9\). Thus \(B_k\) has part supported
on \(S_*\) exactly eight.

After cancelling \(r\) in the proposed divisibility,
the part of \(B'\) away from \(S_*\) divides \(B_k/8\).
Thus \(B'\le3B_k\). Since \(B_k<2d_*r^4\), we must
have \(|a|=r\). The factor three is now absent. Hence
\(B_k/2<B'\le B_k\), which forces the two-parts to agree
and \(B'=B_k\). Expanding this equality gives
\[
  b^2\le C_e b^2\le C_k+C_k^2/(2r^2)<C_k+1,\qquad
  b^4-1=d_*(C_e b^2-C_k)(2r^2+C_e b^2+C_k).
\]
If \(b>1\) the last expression is at least \(2d_*r^2\),
impossible. Thus \(b=1\) and \(e=k\). Reduction modulo
\(d_*\) excludes \(a=-r\). The converse is immediate.
\end{proof}

\subsection{One ring for the two degree thresholds}

Use the second set of factors in Theorem~444.7 of~\cite{Full56}.
We specify the change of the linear conditions and the
integer relations to which they are applied. Fix a standard
enumeration \(W_i\) of computably enumerable sets, and put
\[
          w(i,e):=2+(i+e)^2+i,\qquad u=100,\qquad M:=2q .
\]
The code \(w\) determines both indices by taking the integer
square root of \(w-2\). Use a finite quadratic list
\(Q_j(n_1,\ldots,n_m)=0\) with integer solutions projecting
on the first three coordinates to exactly
\[
\begin{array}{ll}
 (w(i,e),0,0),&e\in W_i,\\
 (1,P(k,r),0),&k=w(i,e),\ e\in W_i,\ r\text{ as in Lemma~\ref{lem:code83}},\\
 (1,1,Mw(i,e)),&e\in W_i .
\end{array}
\]
This is a computably enumerable relation. Use the
representation theorem~\cite{DPR,Mat}, four squares
for nonnegative slots and one variable per gate.
Primes in the required progression exist in unbounded
size by Dirichlet's theorem. Add a free variable and
replace \(n_1\) in every relation by a copy, keeping
\(n_1\) only in its equality with the copy.

Take \(T:=qS,\ J:=1+2T^d,\ s_i:=4^i\) for \(0\le i\le m\).
Take distinct powers of seven \(d>3s_m,\ d_i>4d\).
Put
\[
 \begin{aligned}
 (a_0,a_1,a_2,\ldots)&=(25,4,1,\ldots),\\
 (b_0,b_1,b_2,\ldots)&=(121,(2+3q)^2,1,\ldots),\\
 f_i&:=a_i(1+6JT^{s_i}+18J^2T^{2s_i})
             +J^4(b_i-a_i+6T^{d_i-4d}),\qquad F:=\prod_i f_i .
 \end{aligned}
\]
For \(L:=6\sum_{i=0}^m n_iT^{s_i}\) use rational linear
functionals \(\lambda_j\) with
\[
          \lambda_j(L^2)=n_0^2 Q_j(n_1/n_0,\ldots,n_m/n_0)
\]
as homogeneous identities. Base four separates the unordered
pairs. No test uses the pair \((1,2)\). Set
\(h:=s_0+s_1+s_2\). The ring \(A\) consists of elements of
\(B\) whose expansion over \(\Q\) satisfies
\begin{equation}\label{eq:jet83}
 \gamma+J^2 A_2+J^3 A_3\bmod J^4,\quad
 \gamma\in\Q,\quad \deg A_i<d,\quad
 \lambda_j(A_2)=0,\quad
 [T^h]A_3=18u[T^{s_0+s_3}]A_2 .
\end{equation}
The last equality couples two successive coefficients.
The positive-order terms have pairwise zero products
in this quotient.

The algebra and descent proofs of Section~444 of~\cite{Full56}
apply without a change to the factors. In detail,
the factors are primitive and reciprocal Eisenstein at
three in \(T\); \(J\) is reciprocal Eisenstein at two.
Their values at zero and at \(J=0\) are the same squares
as before. The quotient by \(J^4B\) is
\(\Z[1/(10q)][T]/(J^4)\), so the constants in the quotient
and the conductor give a finite extension \(A\subset B\)
and effective finite generation as there. The two
specialisations have disjoint denominator sets, and
the linear terms of the factors remain independent.
The proof of quadratic descent used only these properties
and the absence of first-order terms in \(A\).
The integral evaluations at every prime are those in
the proof preceding Theorem~448.5 of~\cite{Full56}. The definition
by rational conditions gives \(A=B\cap A^0\), as required
in the restriction argument.

\subsection{The cubic and quartic equations}

For the cubic use \(w=w(i,e)\), \(u_w:=25\cdot4^w\)
and \(G_w:=121\cdot4^w\). Put
\[
 X:=q+2\cdot1660u_w+Mx,\qquad
 Y:=q+2\cdot89u_w^2+My
\]
and take \(Y^2-X^2(Y+u_w X)=0\).
For the remaining equations take \(c=Mw\) and fixed \(u=100\).
Write
\[
 X:=588+q+Mx,\qquad
 Y:=\begin{cases}2749+My&\text{in two variables},\\
                   89+My&\text{in three or four variables}.
   \end{cases}
\]
Let \(t=U-u,\ U\ne0\), and use
\[
       X:=t^2(1+ct)/U,\qquad
       Y:=\begin{cases}
            t^4/U &\text{in two variables},\\
            t^3/U+tV+ct^2W &\text{in three or four variables}.
          \end{cases}
\]
Here \(V=Mv\) and \(W=0\) in three variables,
\(W=Mz\) in four. In all cases use the resultant with
\(f:=t^2(1+ct)-XU\), taken by reducing \(f\) modulo the
following monic polynomial in \(U\):
\[
 g:=\begin{cases}
      t^4-YU &\text{in two variables},\\
      t^3-UY+VUt+W\big(XU+(cu-1)t^2\big)&\text{otherwise}.
    \end{cases}
\]
The identity \(cUt^2=f+XU+(cu-1)t^2\) verifies the
formula. We call the last equation in four variables
a quintic, since its degree there is five.

\begin{lemma}\label{lem:degrees83}
The resultants in two, three and four variables are
geometrically integral of degrees \(4,4,5\), respectively.
Their normalisations are \(\mathbb G_m\) times affine
space of dimension \(0,1,2\), respectively. The two
higher-dimensional hypersurfaces have no nontrivial
additive group action over the algebraic closure.
\end{lemma}
\begin{proof}
The parameter is integral by \(g\) and its inverse is
regular on the finite source since \(f(0)\ne0\) in the
\(U\)-coordinate. Over the generic \(X\)-line there are
three distinct parameter values. In two variables the
degrees of the functions \(X,Y\) are three and four,
so the field index divides both and is one. In the other
cases the three affine functions for \(Y\) differ by their
slopes in \(V\). In all cases the resultant therefore
has three simple roots in \(Y\) generically, and no
factor in \(X\) alone since the leading and constant
coefficients of \(f\) are nonzero constants. This proves
the normalisation and geometric integrality.
The plane degree follows by intersecting with a general
line and clearing \(U\), giving a polynomial of degree four.
In the other cases Lemma~440.3 of~\cite{Full56} gives \(3+1\)
and \(3+2\). As in Theorem~440.1 of~\cite{Full56}, any additive
action lifts and fixes \(U\). On a fixed sheet of a generic
fibre it preserves the intersection with each other sheet.
The equations have linear parts \(V+c(t+t')W\)
for the two other values \(t'\). In one variable this fixes
a point of the affine line. In two variables the independent
linear parts force the action to be trivial, since each
defining linear polynomial is multiplied by a unit in the
polynomial ring in the action parameter, hence by one.
\end{proof}

\begin{proof}[Proof of the positive assertions of Theorem~\ref{th:uniform83}]
For the cubic, the calculation of Section~444 of~\cite{Full56}
gives the unique parameter
\[
        t=U-u_w,\qquad X=t^2/U,\qquad Y=tX
\]
on every \(B\)-point in the shifted coordinates. In that
calculation \(U\equiv G_w\bmod q,\ U\equiv1\bmod2\)
and \(U,u_w^2/U\in B\). It uses the residues of \(X,Y\)
and the monic equation \(U^2-(X+2u_w)U+u_w^2=0\).

For the resultants put \(G=484\). Modulo \(q\) the two
polynomials reduce to \(t^2-XU\) and \(t^j-YU\) with
\(j=4,3\) respectively, at
\(X=384^2/G,\ Y=384^j/G\). Their gcd is \(U-G\).
Indeed \(t^2/U=X\) and \(t^{j-2}=384^{j-2}\) force
\(t=384\) and \(U=G\), also when \(j=4\), since
\(t=-384\) gives the wrong \(U\). These are simple gcds.
Modulo two, \(u=c=0,\ X=Y=1,\ V=W=0\).
Here a factor \(U\) could also occur, so we justify the
unit assertion at two separately.

Over the fraction field the gcd has degree one by the
nonvanishing modulo \(q\) of a minor of corank one in
the multiplication matrix of \(f\) modulo \(g\).
Thus \(U\) is recovered, belongs to \(B\) by normality,
and reduces to \(G\) modulo \(q\) by the gcd identity.
The constant term of \(g\) in the plane case, or that of
\(g+Wf\) otherwise, shows \(u^j/U\in B\).
If \(U\) is divisible by two in the Gauss valuation, then
\(t=U-u\) has positive order and \(1+ct\) is a unit.
The equation for \(X\) gives \(t^2/U\) integral there,
so \(t^j/U\) has positive order, contradicting the
odd residue of \(Y\). Thus \(U\) has order zero and
the first equation gives \(U\equiv1\bmod2\).

In either construction let \(u'\) stand for \(u_w\) or
\(100\), respectively. As in Theorem~444.1 of~\cite{Full56},
\[
 U=C\prod_i f_i^{n_i},\qquad C,\ (u')^j/C\in\Z,\qquad
                            n_0\equiv1\bmod7 ,
\]
using \(j=2\) for the cubic. Indeed \(C\) is a signed
product of powers of two and five, killed modulo \(q\)
by raising to \(408\). Only \(121^{n_0}\) contributes
a factor of order seven after that power, and \(G_w\)
and \(G\) both contribute \(121^{408}\).
In particular a constant point is impossible.

At \(J\) write
\[
       U=u_0(1+JL+J^2L^2/2)\bmod J^3,\qquad
                  u_0=C25^{n_0}4^{n_1}.
\]
The nonzero linear coefficient and the vanishing of the
first coefficient of \(X\) force \(u_0=\pm u_w\) for
the cubic. For the other equations they force \(u_0=u\)
unless \(u_0\) is a root of
\[
             2cZ^2+(1-cu)Z+u(1-cu)=0.
\]
The discriminant \(9a^2-10a+1\), \(a=cu\), lies strictly
between \((3a-2)^2\) and \((3a-1)^2\) for these \(a\).
Thus there is no such rational root.
It follows from the five-adic orders that
\(1-j\le n_0\le1\), hence \(n_0=1\). At two, \(C\)
is a unit since all \(f_i\) reduce to one there. Thus
\(n_1=w\) for the cubic and \(n_1=1\) otherwise.
The sign is positive by reduction at \(q\), and \(C=1\).

For either choice of \(u'\) we have
\[
       (U-u')^2/U=u'J^2L^2\bmod J^4.
\]
This has no cubic term. Thus in the cubic equation
\(X\) forces the quadratic list and \(n_3=0\)
by~\eqref{eq:jet83}. Since \(n_1=w\ge2\) we are in
the first row of the list. Conversely in that row \(n_2=0\)
and the cubic coefficient of \(Y\) at \(T^h\) is
\(1296 u_w^2 n_2 n_1=0\), so both coordinates pass.
In the remaining equations
\[
            X=uJ^2L^2+c u^2J^3L^3\bmod J^4 .
\]
There is no carry since \(d>3s_m\). Comparing coefficients
in~\eqref{eq:jet83} gives
\[
             1296c u^2 n_2=18u\cdot72u n_3 .
\]
Thus \(n_3=c n_2\), and since \(n_1=1\) and \(c>0\),
only the third row can apply. It gives exactly the required
input. Conversely the plane value of \(Y\) vanishes modulo
\(J^4\). For the other two cases choose
\[
                V=X(J^4-1),\qquad W=0 .
\]
This \(V\) is zero modulo \(M\), is \(-X\) modulo
\(J^4\), and gives \(Y\equiv0\bmod J^4\).
One can add arbitrary multiples of \(MJ^4\) in \(B\)
to \(V,W\) when present. In every forward construction
\(U=\prod f_i^{n_i}\) is a unit, the residues at \(2,q\)
give shifted coordinates in \(B\), and the rational
linear tests put them in \(A\). The free exponent gives
infinitely many \(U\), and the free multiples give dense
sets on every such fibre. The affirmative points are
therefore Zariski dense. For a point over \(B\) alone
take \(U=f_0 f_1^w\) in the cubic and \(U=f_0 f_1\)
otherwise, and set optional variables to zero.

Membership over \(A\) is computably enumerable by finite
generation. The cubic with the computable exponential input
therefore gives completeness, and quadratic descent gives
the lower bound by~\cite{GS68}. The universal quartics
and the restriction argument prove the other assertions.
In three variables the quartic is nonnormal: over general
\(X\) its three lines in the \((V,Y)\)-plane intersect
pairwise, with distinct directions. These singular points
sweep out a curve on the surface, so Serre's criterion
applies~\cite{Normality45}.
\end{proof}

\subsection{A fourth variable used only in a coefficient}

\begin{theorem}\label{th:four83}
There is a fixed polynomial \(H(p,x,y,v)\) with integer
coefficients, cubic in \(x,y,v\) and of degree at most two
in \(p\), such that on the same ring
\[
  e\in W_i\quad\Longleftrightarrow\quad
  \exists x,y,v,z\in A\qquad
       H\big(P(w(i,e),7+d_*z),x,y,v\big)=0 .
\]
The four-variable equation has degree thirteen in the
unknowns and no nonzero translation direction. Its
affirmative \(A\)-points are Zariski dense. The fourth
coordinate of a solution can always be taken in \(\Z\).
\end{theorem}

\begin{example}
For \(k=2\), \(C_2=2457020\). The prime
\(r=603695219465249\) satisfies \(r\equiv7\bmod1489\)
and \(r>100\cdot2457021^2\). The choice
\(z=(r-7)/1489=405436681978\) therefore gives an
allowed argument of \(P(2,l)\). This verifies the
arithmetic restriction on the fourth coordinate only.
\end{example}

\begin{proof}
Take \(X:=588+q+Mx,\ Y=89+My,\ V=Mp v\) and use
\[
                  H:=Y^2-X(X+V)(Y+uX+uV).
\]
Here \(p:=P(w(i,e),7+d_*z)\). The term in \(XV^2\)
gives degree thirteen. The equation is monic in \(Y\)
up to a constant after shifting, and its discriminant
before shifting is \((X+V)^2X(X+4u)\), a nonsquare.
Over the algebraic closure a constant translation direction
annihilating the polynomial must fix \(Y,X\) by considering
the coefficient of \(Y\) and first setting \(v=0\)
and varying \(X,z\). More explicitly, differentiating
the coefficient \(-X(X+V)\) gives the identity
\[
 2\dot Y-(2X+V)\dot X-XM(p\dot v+v\dot p)=0 .
\]
The term free of \(X,v\) gives \(\dot Y=0\), that in
\(v\) free of \(X\) gives \(\dot X=0\), and then
\(\dot v=\dot z=0\).

The congruences ensure \(X+V\ne0\). Recover \(U=u+t\)
by \(t:=Y/(X+V)\). The same monic and congruence arguments
as for the cubic with \(w=1\) force \(n_0=n_1=1\),
\(n_3=0\) and hence \(n_2=P(k,r)\) from the second row.
The value \(z_0\) at \(J\) belongs to \(\Z[1/(10q)]\)
by the integral quotient. Hence \(p_0=P(w(i,e),7+d_*z_0)\)
is nonzero by the congruence at \(d_*\) and nonsquareness
of \(d_*\). The first-order term of \(Y=t(X+V)\)
forces \(V_0=0\), thus \(v_0=0\) and \(V_2=Mp_0 v_2\).
The cubic test for \(Y\), whose quadratic term vanishes,
now gives
\[
          1296u^2 n_2 + uM p_0 [T^h](L v_2)=0 .
\]
All coefficients of \(v_2\) are integral outside \(S_*\).
Thus \(p_0\mid n_2\) there, and Lemma~\ref{lem:code83}
forces \(k=w(i,e)\).

Conversely take any permitted \(r\) at this affirmative
code and \(z=(r-7)/d_*\). Then \(p=n_2\). Put
\[
        V:=-216upJ^2 T^{s_1+s_2}+MpJ^4v',\qquad v'\in B .
\]
The quotient \(V/(Mp)\) belongs to \(B\) since the
positive power of \(T\) supplies \(q\). Its quadratic
coefficient is untested and it has zero cubic coefficient.
The two terms in the last test cancel exactly.
This gives an \(A\)-point. For each such \(z\) the free
exponent and \(v'\) give density as before, and infinitely
many distinct \(r\) are permitted, giving density in the
full threefold.
\end{proof}

In particular the exponential in the plane cubic and the
polynomial of degree five in the last coordinate of the
four-variable construction serve different purposes. The
latter varies the input by a polynomial, and its converse
uses only the residue of one coordinate in a localisation.
These constructions operate in a transcendental extension
of \(\Z\). None yields a four-integer polynomial over the
ordinary integers.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}